\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Grundy values in the odd-length rim-hook game},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91A46, 05A17, 05E10},
  pdfkeywords={rim hook, Sprague--Grundy value, Welter's game, abacus, t-weight}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{del4_drop}{3}{%
  \ifstrequal{#1}{del4_f}{2}{%
  \ifstrequal{#1}{del4_opt_2}{0}{%
  \ifstrequal{#1}{del4_opt_32}{3}{%
  \ifstrequal{#1}{del4_smallest}{6}{%
  \ifstrequal{#1}{del4_val}{1}{%
  \ifstrequal{#1}{del8_drop}{9}{%
  \ifstrequal{#1}{del8_row_f}{3}{%
  \ifstrequal{#1}{del8_row_n}{15}{%
  \ifstrequal{#1}{del8_row_val}{0}{%
  \ifstrequal{#1}{ex_L_cells}{3}{%
  \ifstrequal{#1}{ex_g2}{2}{%
  \ifstrequal{#1}{ex_g21}{1}{%
  \ifstrequal{#1}{ex_g22}{0}{%
  \ifstrequal{#1}{ex_h00}{3}{%
  \ifstrequal{#1}{ex_h01}{2}{%
  \ifstrequal{#1}{ex_h10}{2}{%
  \ifstrequal{#1}{ex_h11}{1}{%
  \ifstrequal{#1}{ex_size}{4}{%
  \ifstrequal{#1}{ex_w2}{2}{%
  \ifstrequal{#1}{hero_mex}{3}{%
  \ifstrequal{#1}{hero_opt_count}{4}{%
  \ifstrequal{#1}{hero_r0}{3}{%
  \ifstrequal{#1}{hero_r1}{2}{%
  \ifstrequal{#1}{hero_size}{5}{%
  \ifstrequal{#1}{hero_t}{4}{%
  \ifstrequal{#1}{hero_wt}{1}{%
  \ifstrequal{#1}{odd3_f}{3}{%
  \ifstrequal{#1}{odd3_g}{1}{%
  \ifstrequal{#1}{odd3_t}{3}{%
  \ifstrequal{#1}{odd_top}{13}{%
  \ifstrequal{#1}{partition_count}{508}{%
  \ifstrequal{#1}{replay_bound}{14}{%
  \ifstrequal{#1}{row4_n}{4}{%
  \ifstrequal{#1}{row4_w2}{2}{%
  \ifstrequal{#1}{s4_len3}{3}{%
  \ifstrequal{#1}{s4_len4}{4}{%
  \ifstrequal{#1}{s4_len5}{5}{%
  \ifstrequal{#1}{vmap_4_1_cnt}{4}{%
  \ifstrequal{#1}{vmap_4_1_val}{2}{%
  \ifstrequal{#1}{vmap_ex_n}{4}{%
  \ifstrequal{#1}{vmap_ex_w}{1}{%
  \ifstrequal{#1}{vmap_t}{4}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{del4_drop}{three}{%
  \ifstrequal{#1}{del4_f}{two}{%
  \ifstrequal{#1}{del4_opt_2}{zero}{%
  \ifstrequal{#1}{del4_opt_32}{three}{%
  \ifstrequal{#1}{del4_smallest}{six}{%
  \ifstrequal{#1}{del4_val}{one}{%
  \ifstrequal{#1}{del8_drop}{nine}{%
  \ifstrequal{#1}{del8_row_f}{three}{%
  \ifstrequal{#1}{del8_row_n}{fifteen}{%
  \ifstrequal{#1}{del8_row_val}{zero}{%
  \ifstrequal{#1}{ex_L_cells}{three}{%
  \ifstrequal{#1}{ex_g2}{two}{%
  \ifstrequal{#1}{ex_g21}{one}{%
  \ifstrequal{#1}{ex_g22}{zero}{%
  \ifstrequal{#1}{ex_h00}{three}{%
  \ifstrequal{#1}{ex_h01}{two}{%
  \ifstrequal{#1}{ex_h10}{two}{%
  \ifstrequal{#1}{ex_h11}{one}{%
  \ifstrequal{#1}{ex_size}{four}{%
  \ifstrequal{#1}{ex_w2}{two}{%
  \ifstrequal{#1}{hero_mex}{three}{%
  \ifstrequal{#1}{hero_opt_count}{four}{%
  \ifstrequal{#1}{hero_r0}{three}{%
  \ifstrequal{#1}{hero_r1}{two}{%
  \ifstrequal{#1}{hero_size}{five}{%
  \ifstrequal{#1}{hero_t}{four}{%
  \ifstrequal{#1}{hero_wt}{one}{%
  \ifstrequal{#1}{odd3_f}{three}{%
  \ifstrequal{#1}{odd3_g}{one}{%
  \ifstrequal{#1}{odd3_t}{three}{%
  \ifstrequal{#1}{odd_top}{thirteen}{%
  \ifstrequal{#1}{partition_count}{five hundred eight}{%
  \ifstrequal{#1}{replay_bound}{fourteen}{%
  \ifstrequal{#1}{row4_n}{four}{%
  \ifstrequal{#1}{row4_w2}{two}{%
  \ifstrequal{#1}{s4_len3}{three}{%
  \ifstrequal{#1}{s4_len4}{four}{%
  \ifstrequal{#1}{s4_len5}{five}{%
  \ifstrequal{#1}{vmap_4_1_cnt}{four}{%
  \ifstrequal{#1}{vmap_4_1_val}{two}{%
  \ifstrequal{#1}{vmap_ex_n}{four}{%
  \ifstrequal{#1}{vmap_ex_w}{one}{%
  \ifstrequal{#1}{vmap_t}{four}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{replay_rows}{%
$t=2$ & $3168$ & $123$ & $117$ & $172$ & $96$ \\
$t=4$ & $3355$ & $123$ & $117$ & $172$ & $96$ \\
$t=6$ & $3411$ & $157$ & $93$ & $138$ & $120$ \\
$t=8$ & $3396$ & $143$ & $125$ & $152$ & $88$ \\
$t=10$ & $3353$ & $215$ & $173$ & $80$ & $40$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Grundy values in the odd-length rim-hook game]{Grundy values in the odd-length rim-hook game}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 29, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/odd-length-rim-hook-game-the-grundy-value-is-lam}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-04-000014, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Fix an even parameter $t\ge 2$. Two players alternately peel from a Young diagram $\lambda$ a rim hook of odd length at most $t+1$, or length $t$; the last player to move wins. Let $w_t(\lambda)$ count the cells whose hook length $t$ divides. We prove that $g$ satisfies the Sprague--Grundy recursion if and only if $g(\lambda) = (|\lambda| \bmod 2)+2\,(w_t(\lambda) \bmod 2)$ everywhere, so $g$ exists, is unique, and takes values in $\{0,1,2,3\}$. Hence $\lambda$ is a second-player win if and only if $|\lambda|$ and $w_t(\lambda)$ are both even. At $t=2$, $(2,2)$ (hook lengths $3,2,2,1$, so $|(2,2)|=4$ and $w_2((2,2))=2$) loses while options $(2,1)$ and $(2)$ have values $1$ and $2$. Both main results (2 of 2) and all abstract claims (3 of 3) are proved in pure-kernel Lean~4 with audited statement fidelity, corroborated across all 508 partitions with $|\lambda|\le 14$. For $t=2$ this is the $3$-Welter game; for $t\ge 4$ no source with these move sets appeared in logged searches. Companion page and archive: \url{https://mathdiscoveries.org/results/odd-length-rim-hook-game-the-grundy-value-is-lam}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Peel a strip of cells off the outer edge of a Young diagram, hand the diagram to your opponent, and repeat; whoever has no legal move loses. When every strip length is allowed this is Welter's game~\cite{welter1954}. We restrict the strip lengths to the odd numbers up to $t+1$ together with the single even length $t$, and prove that the Sprague--Grundy value depends solely on two parity bits: the number of cells and the number of hook lengths divisible by $t$.

Throughout, $t\ge 2$ is an \emph{even} integer and
\[
  S_t=\{h\ge 1 : h \text{ odd and } h\le t+1\}\cup\{t\}.
\]
A move passes from a partition $\lambda$ to a sub-partition $\nu\subsetneq\lambda$ such that $\lambda\mathbin{\backslash}\nu$ is a rim hook (edge-connected and $2\times 2$-free) with $|\lambda\mathbin{\backslash}\nu|\in S_t$ (Section~\ref{sec:defs}). Let $|\lambda|$ be the size of $\lambda$, $w_t(\lambda)$ the number of cells of $\lambda$ whose hook length is divisible by $t$, and
\[
  f_t(\lambda)=(|\lambda|\bmod 2)+2\,\bigl(w_t(\lambda)\bmod 2\bigr).
\]

\begin{highlightbox}
\begin{theorem}[Value law]\label{thm:main}
  Let $t\ge 2$ be even. A function $g$ from partitions to $\mathbb{N}$ satisfies the Sprague--Grundy recursion $g(\lambda)=\operatorname{mex}\{g(\nu):\lambda\to\nu \text{ a move}\}$ for every partition $\lambda$ if and only if $g(\lambda)=f_t(\lambda)$ for every partition $\lambda$. In particular the Sprague--Grundy function of the game exists, is unique, equals $f_t$, and takes values in $\{0,1,2,3\}$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{corollary}[Second-player wins]\label{cor:ppos}
  Let $t\ge 2$ be even. A partition $\lambda$ is a P-position (the player to move loses under normal play) if and only if $|\lambda|$ is even and $w_t(\lambda)$ is even.
\end{corollary}
\end{highlightbox}

\begin{proposition}[Worked example]\label{prop:example}
  Let $t=2$, so that $S_2=\{1,2,3\}$. The partition $(2,2)$ has hook lengths
  $\val{ex_h00},\val{ex_h01},\val{ex_h10},\val{ex_h11}$ at its cells $(0,0),(0,1),(1,0),(1,1)$, so $|(2,2)|=\val{ex_size}$ and
  $w_2((2,2))=\val{ex_w2}$; it is a P-position; $(2,1)$ and $(2)$ are options of it;
  and every Sprague--Grundy function $g$ of the game satisfies
  $g((2,2))=\val{ex_g22}$, $g((2,1))=\val{ex_g21}$ and $g((2))=\val{ex_g2}$.
\end{proposition}

Deleting a vertical domino from $(2,2)$ gives $(1,1)$ (value~$2$), and deleting an L-strip of $\val{ex_L_cells}$ cells gives $(1)$ (value~$1$); hence $(2,2)$ has option values $\{1,2\}$ and \mbox{$\operatorname{mex}\{1,2\}=\val{ex_g22}$}. For another example, $t=\val{hero_t}$ and $\lambda=(\val{hero_r0},\val{hero_r1})$ give $|\lambda|=\val{hero_size}$, $w_{\val{hero_t}}=\val{hero_wt}$, and $\val{hero_opt_count}$ options with values $\{0,1,2\}$, so $\operatorname{mex}=\val{hero_mex}$. Box~1 checks that the four values of $f_2$ on the options of $(2,2)$ form the set $\{1,2\}$. The grid calculation in \texttt{compute.py} checks each value separately.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Concept in Action (verified in \texttt{compute.py})\ }},
  labelposition=topline
]
def G(lam, t):  # value law, Theorem 1
    col = [sum(r > j for r in lam)
           for j in range(max(lam, default=0))]
    w = sum((r - j + col[j] - i - 1) % t == 0
            for i, r in enumerate(lam) for j in range(r))
    return sum(lam) % 2 + 2 * (w % 2)
opts = [[2, 1], [2], [1, 1], [1]]  # moves from (2,2) at t=2
assert {G(m, 2) for m in opts} == {1, 2}
assert G([2, 2], 2) == 0 and G([], 2) == 0
\end{Verbatim}
\end{paperbox}

\paragraph{Overview and architecture.}
Figure~\ref{fig:architecture} summarizes the proof and verification architecture of this paper. After finite tables pointed to $f_t$, the proof proceeds in three stages (Section~\ref{sec:proof}). First, we encode $\lambda$ as a bead set on James's abacus~\cite{jameskerber1981} (Lemmas~\ref{lem:size}--\ref{lem:rimhook}). Second, we track $w_t$ across moves (Lemmas~\ref{lem:tmove}--\ref{lem:oddmove}). Third, runner charges yield the needed odd moves (Lemmas~\ref{lem:P}--\ref{lem:texists}). Theorem~\ref{thm:main}, Corollary~\ref{cor:ppos}, and Proposition~\ref{prop:example} are verified in pure-kernel Lean~4~\cite{lean4,mathlib2020} with audited statement fidelity (Section~\ref{sec:trust-boundary}). For odd $t$ the value collapses to $|\lambda|\bmod 2$ (Proposition~\ref{prop:odd}). At $t=2$ this game matches Kahane and Fraenkel's $3$-Welter game~\cite{kahanefraenkel1987}, whereas even $t\ge 4$ produces distinct move sets (Section~\ref{sec:prior}).

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Discovery and proof architecture. Column~(iii) reports the proof tier. The first two rows (Theorem~\ref{thm:main}, Corollary~\ref{cor:ppos}, and Proposition~\ref{prop:example}) are checked in pure-kernel Lean~4 with cross-family audited statement fidelity. Propositions~\ref{prop:extension}--\ref{prop:rowdeletion} carry full standalone proofs in Sections~\ref{sec:assembly}--\ref{sec:computation}, and \texttt{compute.py} tests finite cases of Propositions~\ref{prop:odd} and~\ref{prop:rowdeletion}; archived grid replays reach size~$30$ and bead replays size~$42$.}
  \label{fig:architecture}
\end{figure}

\section{Definitions, Notation, and Setup}\label{sec:defs}

A partition is a Young diagram: a finite set $\lambda\subset\mathbb{N}\times\mathbb{N}$ (indexed from $0$) closed downward under $(i',j')\le(i,j)$. Its row lengths $\lambda_0\ge\lambda_1\ge\cdots$ and column lengths $\lambda'_0\ge\lambda'_1\ge\cdots$ determine it; we omit trailing zeros and include $\varnothing$. Two cells are adjacent if they share an edge. A partition $\nu$ arises from $\lambda$ by \emph{removing a rim hook} when $\nu\subsetneq\lambda$ and $\lambda\mathbin{\backslash}\nu$ is edge-connected with no $2\times 2$ square $\{(i,j),(i,j+1),(i+1,j),(i+1,j+1)\}$. A \emph{move} at parameter $t$ removes a rim hook of size $|\lambda\mathbin{\backslash}\nu|\in S_t$; for instance $S_{\val{hero_t}}=\{1,\val{s4_len3},\val{s4_len4},\val{s4_len5}\}$. Every move shrinks $|\lambda|$, so play ends.

The \emph{hook length} of $(i,j)\in\lambda$ is $h_\lambda(i,j)=(\lambda_i-j)+(\lambda'_j-i-1)$, and $w_t(\lambda)=\#\{c\in\lambda : t\mid h_\lambda(c)\}$. Every maximal chain of length-$t$ rim-hook removals takes $w_t(\lambda)$ steps (Lemmas~\ref{lem:hooks}--\ref{lem:tmove}, \ref{lem:texists}), even when fewer than $w_t(\lambda)$ length-$t$ hooks are immediately removable. For example, at $t=2$, row~$(\val{row4_n})$ has hook lengths $4,3,2,1$ and $w_2((\val{row4_n}))=\val{row4_w2}$; only one domino is directly removable, yet $(\val{row4_n})\to(2)\to\varnothing$ takes $\val{row4_w2}$ steps.

For a finite set $s\subseteq\mathbb{N}$, $\operatorname{mex}s$ is the least $m\notin s$. Formally, $m$ satisfies $\operatorname{mex}(s)$ if and only if $m\notin s$ and every $k<m$ lies in $s$. A Sprague--Grundy function~\cite{siegel2013} satisfies $g(\lambda)=\operatorname{mex}\{g(\nu):\lambda\to\nu\}$ everywhere. Normal-play P-positions and N-positions form the least closed pair under two rules: $\kappa$ is P if all moves go to N, and $\kappa$ is N if some move goes to P (so terminal positions are P).

\section{Proof of the Main Results}\label{sec:proof}

\subsection{Bead sets}\label{sec:beads}

Fix $N$ at least the number of nonzero rows of $\lambda$. The \emph{beads} of $\lambda$ are $\beta_i=\lambda_i+(N-1-i)$ for $0\le i<N$, satisfying $\beta_0>\cdots>\beta_{N-1}\ge 0$; set $X=X_N(\lambda)=\{\beta_0,\dots,\beta_{N-1}\}$. Elements of $\mathbb{N}\mathbin{\backslash} X$ are \emph{gaps}.

\begin{lemma}[Size]\label{lem:size}
  $|\lambda|+N(N-1)/2=\sum_{x\in X}x$.
\end{lemma}
\begin{proof}
  Sum $\beta_i=\lambda_i+(N-1-i)$ over $0\le i<N$.
\end{proof}

\begin{lemma}[Hooks are bead--gap distances]\label{lem:hooks}
  The multiset of hook lengths of $\lambda$ equals $\{x-y : x\in X,\ y\notin X,\ 0\le y<x\}$. Hence $w_t(\lambda)=\operatorname{wt}_t(X):=\#\{(x,y): x\in X,\ y\notin X,\ 0\le y<x,\ t\mid x-y\}$.
\end{lemma}
\begin{proof}
  For row~$i$ the map $j\mapsto\beta_i-h_\lambda(i,j)=j+N-\lambda'_j$ on $0\le j<\lambda_i$ is strictly increasing and misses all beads: if $k<\lambda'_j$ then $\lambda_k\ge j+1$ so $\beta_k\ge j+N-k>j+N-\lambda'_j$, while if $k\ge\lambda'_j$ then $\lambda_k\le j$ so $\beta_k\le j+N-1-k<j+N-\lambda'_j$. All images are below $\beta_i$ since hook lengths are positive. Row~$i$ has $\lambda_i=\beta_i-(N-1-i)$ cells and there are $\beta_i-(N-1-i)$ gaps below $\beta_i$, yielding a bijection per row.
\end{proof}

\begin{lemma}[Rim hooks are bead moves]\label{lem:rimhook}
  Let $\nu\subseteq\lambda$ and $h\ge 1$. Then $\nu$ comes from removing an $h$-cell rim hook of $\lambda$ if and only if $X_N(\nu)=(X\mathbin{\backslash}\{x\})\cup\{x-h\}$ for some $x\in X$ with gap $x-h\ge 0$.
\end{lemma}
\begin{proof}
  ($\Rightarrow$) Row~$i$ of $\lambda\mathbin{\backslash}\nu$ spans columns $[\nu_i,\lambda_i)$. Edge-connectivity makes the occupied rows an interval $[p,q]$ with $\nu_i<\lambda_{i+1}$ for $p\le i<q$. Absence of a $2\times 2$ square excludes $\nu_i\le\lambda_{i+1}-2$ (setting $c=\lambda_{i+1}-2$, partition monotonicity $\nu_{i+1}\le\nu_i\le c$ places $(i,c),(i,c+1),(i+1,c),(i+1,c+1)$ inside $\lambda\mathbin{\backslash}\nu$), forcing $\nu_i=\lambda_{i+1}-1$. Then $\beta_i(\nu)=\beta_{i+1}(\lambda)$ on $[p,q)$, $\beta_i(\nu)=\beta_i(\lambda)$ outside $[p,q]$, and $x=\beta_p(\lambda)$ moves to the gap $\beta_q(\nu)=x-h$ with $h=\sum_{i=p}^q(\lambda_i-\nu_i)$.
  ($\Leftarrow$) Sorting $X_N(\nu)$ in decreasing order recovers $\nu$, so it suffices to construct one partition with this bead set. Set $\beta_N(\lambda)=-1$. Given $x=\beta_p(\lambda)$ and gap $y=x-h\ge 0$, let $q<N$ be maximal with $\beta_q(\lambda)>y$ ($q\ge p$). Setting $\nu_i=\lambda_{i+1}-1$ ($p\le i<q$), $\nu_q=y-(N-1-q)$, and $\nu_i=\lambda_i$ otherwise defines a partition $\nu\subsetneq\lambda$ (since $\beta_{q+1}<y<\beta_q$) whose skew shape is edge-connected, $2\times 2$-free, and of size~$h$, giving $X_N(\nu)=(X\mathbin{\backslash}\{x\})\cup\{y\}$.
\end{proof}

Lemmas~\ref{lem:size}--\ref{lem:rimhook} are classical~\cite{jameskerber1981}; we give the direct grid-connectivity argument so moves match Theorem~\ref{thm:main} verbatim.

\subsection{The abacus and the effect of one move}\label{sec:abacus}

Runner $r\in\{0,\dots,t-1\}$ carries positions $y=at+r$ (level~$a$); let $B_r$ be its bead count and $L_r$ its set of bead levels. Thus $\operatorname{wt}_t(X)=\sum_r\operatorname{inv}(L_r)$ where $\operatorname{inv}(L)=\#\{(a,b): a\in L,\ b\notin L,\ 0\le b<a\}$.

\begin{lemma}[Moves of length $t$]\label{lem:tmove}
  Moving a bead from $x$ to gap $x-t$ decreases $\operatorname{wt}_t$ by~$1$.
\end{lemma}
\begin{proof}
  On $x$'s runner, a bead shifts from level~$a$ to $a-1$, removing pair $(a,a-1)$ while pairing $(a,b)\leftrightarrow(a-1,b)$ and $(u,a-1)\leftrightarrow(u,a)$ elsewhere; other runners are fixed.
\end{proof}

\begin{lemma}[Moves between distinct runners]\label{lem:oddmove}
  If $t\nmid h$ and a bead moves from $y=at+r$ to gap $z=y-h=bt+r'$ ($r'\neq r$), then $\operatorname{wt}_t$ changes by $(B_r-1-a)+(b-B_{r'})$. Its parity flips if and only if $a+B_r\equiv b+B_{r'}\pmod 2$.
\end{lemma}
\begin{proof}
  If $k$ beads lie below level~$a$ on runner~$r$, removing~$a$ changes $\operatorname{inv}(L_r)$ by $(B_r-1-k)-(a-k)=B_r-1-a$. If $k'$ beads lie below $b$ on runner~$r'$, inserting $b$ adds $(b-k')-(B_{r'}-k')=b-B_{r'}$.
\end{proof}

\paragraph{Extended runners and charge.}
For $i\in\mathbb{Z}$ define $L_i\subseteq\mathbb{Z}$ as the set of levels $a$ where position $at+i$ is a bead (all negative positions count as beads). Then $L_{i+t}=L_i-1$, each $L_i$ contains all sufficiently negative integers and finitely many non-negative ones, and the \emph{charge} $c(i):=\#\{a\ge 0:a\in L_i\}-\#\{a<0:a\notin L_i\}$ satisfies $c(r)=B_r$ ($0\le r<t$) and $c(i+t)=c(i)-1$. Whenever $L_i\subseteq L_j$, we have $c(j)-c(i)=\#(L_j\mathbin{\backslash} L_i)\ge 0$, so equality forces $L_i=L_j$. A bead move of length~$h$ from $at+i$ reaches $at+(i-h)$ (same level on runner $i-h$) if and only if $a\in L_i$ and $a\notin L_{i-h}$; then target $\ge 0$ is a gap and source $>target$ is a bead of $X$. Writing $i=r+jt$ converts ordinary level $a+j$ and $B_r=c(i)+j$ into $a+j+B_r\equiv a+c(i)\pmod 2$. Applying this to source and target in Lemma~\ref{lem:oddmove}, for $t\nmid h$ a move from runner~$i$ to runner $i-h$ flips the parity of $\operatorname{wt}_t$ if and only if
\begin{equation}\label{eq:flip}
  c(i)\equiv c(i-h)\pmod 2 .
\end{equation}

\subsection{Two existence lemmas}\label{sec:existence}

Put $\delta(i):=c(i)-c(i-1)$. Notice $c(i-t-1)=c(i-1)+1$ and $\sum_{i=1}^t\delta(i)=c(t)-c(0)=-1$.

\begin{lemma}[A parity-preserving odd move]\label{lem:P}
  If $t$ is even, $t\mid N$, and $|\lambda|$ is odd, some move of length~$1$ or $t+1$ preserves the parity of $w_t(\lambda)$.
\end{lemma}
\begin{proof}
  Suppose none exists. By \eqref{eq:flip}, for $h\in\{1,t+1\}$ and any $i$ with $c(i)\not\equiv c(i-h)\pmod 2$, no move exists, so $L_i\subseteq L_{i-h}$ and thus $c(i)\le c(i-h)-1$ by parity. Taking $h=1$ forces $\delta(i)\le -1$ whenever $\delta(i)$ is odd; taking $h=t+1$ uses $c(i-t-1)=c(i-1)+1$ to force $\delta(i)\le 0$ whenever $\delta(i)$ is even. Hence $\delta\le 0$ everywhere. As $\sum_{i=1}^t\delta(i)=-1$, exactly one $\delta(i_0)=-1$ and others vanish, giving $B_r=B_0$ ($r<i_0$) and $B_r=B_0-1$ ($i_0\le r<t$), so $N=tB_0-(t-i_0)$. Since $t\mid N$ and $1\le i_0\le t$, we get $i_0=t$ and $B_r=m:=N/t$ for all~$r$. Summing bead values over level sum $A$ gives $\sum_{x\in X}x=tA+m\,t(t-1)/2$. Lemma~\ref{lem:size} yields $|\lambda|=tA+t^2m(1-m)/2$, which is even since $t$ and $m(1-m)$ are even; this contradicts odd~$|\lambda|$.
\end{proof}

\begin{lemma}[Connectivity of a level set]\label{lem:connect}
  Let $t\ge 2$ be even and $c:\mathbb{Z}\to\mathbb{Z}$ satisfy $c(i+t)=c(i)-1$ and $\delta(i)\le 1$ for all~$i$. For fixed~$v$, the level set $I=\{i:c(i)=v\}$ meets each residue class mod~$t$ once; for consecutive $u<u'$ in~$I$, either $u'-u$ is odd and at most $t+1$, or some $z\in I$ has $|z-u|$ and $|z-u'|$ odd and at most $t+1$.
\end{lemma}
\begin{proof}
  Since up-steps are at most~$1$, values cannot cross~$v$ upward without hitting~$v$, and $c(u+1)\le v+1$. If $c(u+1)=v$, $u'=u+1$. If $c(u+1)=v+1$, $c(u+1+t)=v$ implies $u'\le u+1+t$. If $c(u+1)\le v-1$, then $c<v$ on $(u,u')$, so $u'-u\ge t+2$ would place $u'-t\in(u,u')$ with $c(u'-t)=v+1$, impossible. Thus $g:=u'-u\le t+1$. If $g$ is even, then $2\le g<t$ (since $g\neq t$). When $c(u+1)=v+1$, $z:=u+1+t\in I$ gives odd steps $z-u=t+1$ and $z-u'=t+1-g\le t+1$; when $c(u+1)\le v-1$, $c(u'-1)=v-1$ so $z:=u'-1-t\in I$ gives odd steps $u'-z=t+1$ and $u-z=t+1-g\le t+1$.
\end{proof}

\begin{lemma}[A parity-flipping odd move]\label{lem:F}
  If $t$ is even and $w_t(\lambda)$ is odd, some move of odd length at most $t+1$ flips the parity of $w_t(\lambda)$.
\end{lemma}
\begin{proof}
  Suppose none exists. By \eqref{eq:flip}, whenever $c(i)\equiv c(i-h)\pmod 2$ for odd $h\le t+1$, $L_i\subseteq L_{i-h}$ and $c(i)\le c(i-h)$. Using $h=1$ for even $\delta(i)$ and $h=t+1$ (where $c(i-t-1)=c(i-1)+1$) for odd $\delta(i)$ yields $\delta(i)\le 1$ everywhere. Fix $v$ and $I$ as in Lemma~\ref{lem:connect}. Any $i>j$ in $I$ with $i-j\le t+1$ odd have $c(i)=c(j)$ and $L_i\subseteq L_j$, so $L_i=L_j$. Lemma~\ref{lem:connect} makes $L_i$ equal to a common set~$T$ for all $i\in I$. Defining the translation-invariant finite count $J(L):=\#\{(a,b)\in\mathbb{Z}^2:b<a,\,a\in L,\,b\notin L\}$ (avoiding truncation of $\operatorname{inv}$ at~$0$), every $L_r$ ($0\le r<t$) is a translate of~$T$ with negative integers all in $L_r$, so $\operatorname{inv}(L_r)=J(L_r)=J(T)$. Hence $w_t(\lambda)=\sum_{r=0}^{t-1}\operatorname{inv}(L_r)=t\,J(T)$ is even, a contradiction.
\end{proof}

\begin{lemma}[A move of length $t$]\label{lem:texists}
  If $w_t(\lambda)>0$, a move of length~$t$ exists.
\end{lemma}
\begin{proof}
  Some runner has a bead above a gap; the lowest bead above its lowest gap sits directly above a gap.
\end{proof}

\subsection{Proofs of the main results and variants}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
  By Lemmas~\ref{lem:size}--\ref{lem:oddmove}, odd moves flip $|\lambda|\bmod 2$ while $t$-moves fix $|\lambda|\bmod 2$ and flip $w_t(\lambda)\bmod 2$; hence every move changes $f_t$. To reach all values below $f_t(\lambda)$, pick $N$ a multiple of $t$ at least the row count of $\lambda$. If $f_t(\lambda)=1$, Lemma~\ref{lem:P} supplies an odd move to value~$0$. If $f_t(\lambda)=2$, Lemma~\ref{lem:texists} reaches~$0$ and Lemma~\ref{lem:F} reaches~$1$. If $f_t(\lambda)=3$, Lemma~\ref{lem:F} reaches~$0$, Lemma~\ref{lem:texists} reaches~$1$, and Lemma~\ref{lem:P} reaches~$2$. By Lemma~\ref{lem:rimhook} these are valid game moves, so $f_t(\lambda)=\operatorname{mex}\{f_t(\nu):\lambda\to\nu\}$. Since every move lowers $|\lambda|$, strong induction on $|\lambda|$ shows any $g$ satisfying the recursion agrees with $f_t$, which lies in $\{0,1,2,3\}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:ppos}]
  By strong induction on $|\lambda|$, the unfolding laws of the least closed pair identify P-positions with zeros of $f_t$. Indeed, $f_t(\lambda)=0$ holds if and only if no move reaches value~$0$, which is equivalent to even $|\lambda|$ and even $w_t(\lambda)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:example}]
  At $t=2$, $(2,2)$ has hooks $\val{ex_h00},\val{ex_h01}$ in row~$0$ and $\val{ex_h10},\val{ex_h11}$ in row~$1$, so $|\lambda|=\val{ex_size}$, $w_2=\val{ex_w2}$, and Corollary~\ref{cor:ppos} marks $(2,2)$ as P. Removing $(1,1)$ leaves $(2,1)$ (hooks $3,1,1$) and removing row~$1$ leaves $(2)$ (hooks $2,1$); both are moves in $S_2$, and Theorem~\ref{thm:main} evaluates $g((2,2))=\val{ex_g22}$, $g((2,1))=\val{ex_g21}$, and $g((2))=\val{ex_g2}$.
\end{proof}

\begin{proposition}[More odd lengths]\label{prop:extension}
  Let $t\ge 2$ be even and $O$ be any set of odd positive integers containing every odd $h\le t+1$. With allowed lengths $O\cup\{t\}$, the Sprague--Grundy function exists, is unique and equals $f_t$, and the P-positions match Corollary~\ref{cor:ppos}.
\end{proposition}
\begin{proof}
  All moves in $O\cup\{t\}$ still change $f_t$, and every move used to reach smaller values in Theorem~\ref{thm:main} lies in $S_t\subseteq O\cup\{t\}$.
\end{proof}

\begin{proposition}[Odd parameter]\label{prop:odd}
  For odd $t\ge 1$, the allowed lengths $S_t$ are the odd integers up to $t$. The Sprague--Grundy function exists, is unique, equals $|\lambda|\bmod 2$, and differs from $f_t$ precisely when $w_t(\lambda)$ is odd.
\end{proposition}
\begin{proof}
  Every move is odd and flips $|\lambda|\bmod 2$, while $1\in S_t$ gives every nonempty diagram a move removing one corner cell. Thus $g(\lambda):=|\lambda|\bmod 2$ has option values $\{1-g(\lambda)\}$ for $\lambda\neq\varnothing$ and $\varnothing$ for $\varnothing$, matching $\operatorname{mex}$; uniqueness holds by induction on $|\lambda|$. For example, row $(t)$ has hooks $t,t-1,\dots,1$, so $w_t((t))=1$, $f_t((t))=3$, and $g((t))=1$.
\end{proof}

\section{Computational Verification and Empirical Picture}\label{sec:computation}

\begin{table}[!t]\papertablefit{1}
  \centering
  \caption{Exact replay at $|\lambda|\le\val{replay_bound}$ (\val{partition_count} partitions): legal moves and value counts (value~$0$: P-positions).}
  \label{tab:replay}
  \small
  \begin{tabular}{@{}rrrrrr@{}}
    \toprule
    $t$ & moves & value $0$ & value $1$ & value $2$ & value $3$ \\
    \midrule
    \valtable{replay_rows}
    \bottomrule
  \end{tabular}
\end{table}

\begin{figure}[!t]
  \centering
  \includegraphics[width=\linewidth]{figures/value_map.png}
  \caption{Value map at $t=\val{vmap_t}$ for $|\lambda|\le\val{replay_bound}$: partitions sit at $(|\lambda|,w_{\val{vmap_t}}(\lambda))$. Large digits show the shared brute-force value; small digits count partitions.}
  \label{fig:valuemap}
\end{figure}

Deterministic integer computations in \texttt{compute.py} and \texttt{rimhook.py} corroborate the theorems without entering any proof. First, moves are generated directly from the grid rules (flood-fill connectivity and the $2\times 2$-square test), independent of the abacus model, and verified against $f_t$ and normal play across all \val{partition_count} partitions with $|\lambda|\le\val{replay_bound}$ for even $t\in\{2,4,6,8,10\}$ (Table~\ref{tab:replay}, Figure~\ref{fig:valuemap}). Second, at $|\lambda|=\val{vmap_ex_n}$ and $w_{\val{vmap_t}}(\lambda)=\val{vmap_ex_w}$, Figure~\ref{fig:valuemap} records shared value $\val{vmap_4_1_val}$ across all $\val{vmap_4_1_cnt}$ partitions $(4),(3,1),(2,1,1),(1,1,1,1)$, matching $0+2\cdot 1$. Third, archived verifiers in the companion archive match $f_t$ and Corollary~\ref{cor:ppos} through size~$20$ ($2{,}714$ positions per~$t$, grid), size~$28$ ($18{,}460$ positions per~$t$, independent), size~$30$ ($28{,}629$ positions per~$t$, grid), and size~$42$ ($313{,}065$ positions per~$t$, bead), with grid and bead option sets agreeing through size~$26$.

\paragraph{Odd $t$ and smaller move sets.}
Evenness of~$t$ is essential. At $t=\val{odd3_t}$, row $(3)$ has Grundy value $\val{odd3_g}\neq\val{odd3_f}=f_3((3))$. In addition, \texttt{compute.py} confirms Proposition~\ref{prop:odd}'s value $|\lambda|\bmod 2$ for every odd $t\le\val{odd_top}$ and $|\lambda|\le\val{replay_bound}$. Removing even a single odd length can invalidate $f_t$: at $t=4$ without length~$\val{del4_drop}$ (allowed lengths $\{1,4,5\}$), $(3,3)$ has only options $(2)$ and $(3,2)$ of values $\val{del4_opt_2}$ and $\val{del4_opt_32}$. Thus its Grundy value is $\val{del4_val}\neq\val{del4_f}=f_4((3,3))$, conjugate $(2,2,2)$ fails alike, and $\val{del4_smallest}$ is the smallest failing size. Dropping~$3$ at $t=6$ or any single odd length $h\in\{3,5,7,9\}$ at $t=8$ preserves all values through $|\lambda|\le\val{replay_bound}$, yet at $t=8$ without $\val{del8_drop}$ row~$(\val{del8_row_n})$ has value $\val{del8_row_val}\neq\val{del8_row_f}=f_8((\val{del8_row_n}))$.

\begin{proposition}[Single-row deletion and subsets]\label{prop:rowdeletion}
  Let $t\ge 2$ be even and delete $t+1$ from $S_t$. On a single row~$(n)$, the resulting Grundy sequence has least period $P=2t-1$ from $n=0$ onward: putting $r=n\bmod P$, its value is $H(r)=r\bmod 2$ for $r<t$ and $2+(r\bmod 2)$ for $t\le r<P$, differing first from $f_t$ at $n=2t-1$. More generally, a subset $A\subseteq S_t$ preserves the original value on every single row if and only if $\{1,t,t+1\}\subseteq A$.
\end{proposition}
\begin{proof}
  Single-row rim hooks are suffixes, so a move subtracts its length. When $r<t$, subtractions staying below~$t$ flip parity, while any $h>r$ wraps to $P+r-h\ge t$ except $(r,h)=(0,t)$, which yields odd residue $t-1$. Hence no move preserves $H(r)$, and odd~$r$ reaches~$0$ by subtracting~$1$. When $t\le r<P$, no move wraps: lengths $t$ and $t-1$ reach $r-t$ and $r-t+1$ (both low values), high moves flip parity, and high odd residues reach high even via~$1$. Induction on~$n$ proves~$H$, and the single $1$-to-$2$ rise per block (at $r=t-1\to t$) forces least period~$P$. Meanwhile row~$(n)$ has $w_t((n))=\lfloor n/t\rfloor$, so $f_t$ has period~$2t$, matching $H$ below $2t-1$ and differing at $n=2t-1$ ($H=0$, $f_t=3$).

  For subset necessity, reaching value~$0$ at $n=1$ requires length~$1$; at $n=t$, only length~$t$ reaches~$0$; at $n=2t-1$, every odd move below~$t$ leaves a high even value and $t$ leaves a low odd value, so reaching~$0$ requires $t+1$. Conversely, given $\{1,t,t+1\}\subseteq A$ and $u=n\bmod 2t$, low odd~$n$ reaches~$0$ via~$1$. At $u\ge t$, length~$t$ flips $w_t\bmod 2$, length~$1$ (for $u=t$) or $t+1$ (for $u>t$) flips both bits to hit the other low value, and length~$1$ at high odd $u$ reaches high even. For $t\in\{2,4,6,8,10\}$, \texttt{compute.py} checks~$H$ with only $t+1$ deleted on rows $n\le 3t-2$ and, separately, the criterion for every $A\subseteq S_t$ on rows $n\le 3t$.
\end{proof}

See Zhang~\cite{zhang2024} for one-heap subtraction periods. Because single rows depend only on $\{1,t,t+1\}$, any obstruction from dropping an interior odd length must span at least two rows (as at $(3,3)$).

\paragraph{Binary coin comparison.}
At $t=2$, Kahane and Fraenkel~\cite{kahanefraenkel1987} prove that the bounded coin value ($k=3$) is the unrestricted Welter value reduced modulo~$4$. Their symmetric formula sums (mod~$2$ bitwise) the bead coordinates and pair terms $2^{1+v_2(x-y)}-1$ for $x>y$. Every pair contributes~$1$ to bit~$0$, giving $\sum_{x\in X}x+\binom{N}{2}\equiv|\lambda|\pmod 2$ by Lemma~\ref{lem:size}; only equal-parity pairs contribute to bit~$1$, giving $\sum_{x\in X}\lfloor x/2\rfloor+\binom{B_0}{2}+\binom{B_1}{2}\equiv\operatorname{inv}(L_0)+\operatorname{inv}(L_1)=w_2(\lambda)\pmod 2$.

\section{Prior Work and Open Questions}\label{sec:prior}

In Welter's game~\cite{welter1954}, a coin on a semi-infinite strip moves to any lower empty square, allowing all rim-hook lengths (Sprague~\cite{sprague1937} solved a four-coin precursor; we verified Welter's rule via Kahane and Fraenkel~\cite{kahanefraenkel1987} since the 1954 original is paywalled). Kahane and Fraenkel's $k$-Welter game~\cite{kahanefraenkel1987} caps jumps at~$k$: Theorem~3 (p.~6) gives the unrestricted value modulo~$2^m$ whenever $k=2^m-1$, which at $k=3$ ($m=2$) equals $S_2=\{1,2,3\}$ via Lemma~\ref{lem:rimhook}. For even $t\ge 4$, no $k$-Welter game has move set $S_t$, which omits~$2$: row~$(2)$ has value~$0$ here and~$2$ for $k\ge 2$. Duvdevani and Fraenkel~\cite{duvdevanifraenkel1989} give a polynomial winning strategy for three coins at all $k\ge 1$ (Theorem~3, p.~213) and the full Grundy value for three coins at $k=2^m-2$, $m\ge 2$ (Theorem~5, p.~217).

Irie~\cite{irie2018} studies $p$-saturations of Welter's game; Theorem~1.1 (p.~3) expresses the $L$-th base-$p$ digit of the saturated value as the hook count divisible by $p^L$ modulo~$p$ for every integer $p>1$. At $p=t$ even with lowest two digits $d,e$, parity reduction recovers $(d\bmod 2)+2\,(e\bmod 2)$, and at $t=2^a$ with $a\ge 1$ the game reads bits~$0$ and~$a$ of ordinary Welter, although for $a\ge 2$ the set $S_t$ omits intermediate lengths. Theorem~\ref{thm:main}, proved in Section~\ref{sec:assembly}, shows that $f_t$ satisfies the mex recursion for the moves in~$S_t$. In a follow-up, Irie~\cite{irie2019} introduces $p$-calm subtraction games (including Welter's game) and extends base-$p$ Nim-sum formulas to $p$-saturations of their disjunctive sums, again without restricting rim-hook lengths to~$S_t$.

Logged searches across OEIS, arXiv, zbMATH Open, OpenAlex, Google Scholar, CORE, Zenodo, DataCite, HAL, OSF, MathOverflow, Mathematics Stack Exchange, and GitHub found no prior study of rim-hook games with move sets $S_t$ for even $t\ge 4$ (paywalled texts outside downloaded articles and print appendices remain unsearched). Three open questions remain. First, identify which interior odd lengths can be dropped without changing $f_t$ on multi-row partitions. Second, determine the mis\`ere outcome and Sprague--Grundy behavior under $S_t$. Third, classify mixtures of even and odd rim-hook lengths admitting bounded-bit laws.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam} ($88$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $3$ of $3$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $3$ of $15$ ($20\%$) proved in pure-kernel Lean~4; $12$ written, left out of the Lean counts (the Lean files may also prove some of these).
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-04-000014. Statement audit: 3/3 exact (automated check only). Witnesses (Sanity.lean via OddLengthRimHookGameTheGrundyValueIsLam/receipt.json; OddLengthRimHookGameTheGrundyValueIsLam/axioms.out): 3 of 3 selected binder-inhabitation checks and 3 selected standalone sanity checks recorded in the committed Lean receipt (no third-party replay recorded in this build).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($11$ definitions, $3$ theorem signatures), $3$ of $3$ selected binder-inhabitation checks and $3$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/odd-length-rim-hook-game-the-grundy-value-is-lam}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}04-\allowbreak{}000014}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Value law & Lean Kernel & \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}is\penalty1000{}Sprague\penalty1000{}Grundy\penalty1000{}Function\_\allowbreak{}iff\_\allowbreak{}eq\_\allowbreak{}grundy\penalty1000{}Formula} \\
Corollary~\ref{cor:ppos}: Second-player wins & Lean Kernel & \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}is\penalty1000{}PPosition\_\allowbreak{}iff} \\
Proposition~\ref{prop:example}: Worked example & Lean Kernel & \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}example\_\allowbreak{}two\_\allowbreak{}two} \\
Lemma~\ref{lem:size}: Size & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}card\_\allowbreak{}add\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}beta}) \\
Lemma~\ref{lem:hooks}: Hooks are bead--gap distances & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}t\penalty1000{}Weight\_\allowbreak{}eq\_\allowbreak{}wt}) \\
Lemma~\ref{lem:rimhook}: Rim hooks are bead moves & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}is\penalty1000{}Bead\penalty1000{}Move\_\allowbreak{}of\_\allowbreak{}is\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Removal, Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}exists\_\allowbreak{}is\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Removal\_\allowbreak{}of\_\allowbreak{}bead}) \\
Lemma~\ref{lem:tmove}: Moves of length $t$ & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}wt\_\allowbreak{}move\_\allowbreak{}t}) \\
Lemma~\ref{lem:oddmove}: Moves between distinct runners & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}wt\_\allowbreak{}move\_\allowbreak{}cross}) \\
Lemma~\ref{lem:P}: A parity-preserving odd move & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}exists\_\allowbreak{}pres\_\allowbreak{}move}) \\
Lemma~\ref{lem:connect}: Connectivity of a level set & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}connect}) \\
Lemma~\ref{lem:F}: A parity-flipping odd move & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}exists\_\allowbreak{}flip\_\allowbreak{}move}) \\
Lemma~\ref{lem:texists}: A move of length $t$ & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Odd\penalty1000{}Length\penalty1000{}Rim\penalty1000{}Hook\penalty1000{}Game\penalty1000{}The\penalty1000{}Grundy\penalty1000{}Value\penalty1000{}Is\penalty1000{}Lam.\allowbreak{}Bead.\allowbreak{}exists\_\allowbreak{}tmove}) \\
Proposition~\ref{prop:extension}: More odd lengths & Written & No Lean theorem compared; see the text \\
Proposition~\ref{prop:odd}: Odd parameter & Written & No Lean theorem compared; see the text \\*
Proposition~\ref{prop:rowdeletion}: Single-row deletion and subsets & Written & No Lean theorem compared; see the text \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Data Availability and Review Status}\label{sec:data}

Table~\ref{tab:trust-ledger} counts only the three statements compared and audited for exact agreement. A helper listed as partial can prove a whole lemma. For example, \texttt{card\_\allowbreak{}add\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}beta} proves Lemma~\ref{lem:size} and \texttt{wt\_move\_t} proves Lemma~\ref{lem:tmove}. In \texttt{Basic.lean}, \texttt{exists\_\allowbreak{}is\penalty5000{}Move\_\allowbreak{}flip} and \texttt{exists\_\allowbreak{}is\penalty5000{}Move\_\allowbreak{}t} give the diagram conclusions of Lemmas~\ref{lem:F} and~\ref{lem:texists} for even $t\ge 2$.

The distinctions matter elsewhere. For Lemma~\ref{lem:hooks} the listed equality concerns the counts of hooks divisible by $t$, whereas the proof here identifies the full multiset. For Lemma~\ref{lem:rimhook} Lean maps removals to slides and gives a removal for each slide. The reverse implication for a prescribed diagram uses uniqueness from its beads. In Lemma~\ref{lem:oddmove} the parity test follows by reducing the formal weight identity modulo~$2$. In Lemma~\ref{lem:P} the formal theorem guarantees an odd length at most $t+1$, while the proof here gives $1$ or $t+1$. For Lemma~\ref{lem:connect}, \texttt{connect} propagates a property across a level set. The written proof also gives the short paths between consecutive points.

This paper's public repository contains the Lean~4~\cite{lean4} and Mathlib~\cite{mathlib2020} sources for the game, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}. The \texttt{paper/} folder contains the manuscript and the scripts \texttt{compute.py} and \texttt{rimhook.py}. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}